\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=26mm,top=23mm,bottom=24mm,headheight=14pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{RGB}{24,67,91}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Affine dependence characterizes entropy identification by anchored exponential tilts},pdfauthor={Etsuo Kato}}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{remark}{Remark}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Affine dependence characterizes entropy\\[3pt] identification by anchored exponential tilts\par}
\vspace{10pt}
{\large Etsuo Kato\par}
\smallskip{\small 3 January 2027\par}
\end{center}
\begin{abstract}
Fix a finite alphabet and a system of linear moment constraints admitting a strictly positive distribution. From each positive feasible distribution, form a reference distribution by exponential tilting along the constraint rows. Suppose the starting distribution always minimizes a common $f$-divergence to this reference over the positive feasible set. We prove that these tests force a nonnegative multiple of relative entropy exactly when the distinct statistic vectors are affinely dependent. Otherwise every finite convex generator passes. This resolves the question for several statistics posed in the author’s earlier work on likelihood tilts. The proof uses a minimal dependence, a vertex whose mass can approach zero and the curvature of log-normalizer level sets. It allows nondifferentiable generators and ties. For tilts restricted to a subspace, finitely many tests of the quadratic generator at one anchor determine whether every generator passes. Two five-point examples show that a direction separating all sites can fail to identify relative entropy even among strictly convex $C^2$ generators with unique minimizers.

\end{abstract}

\section{The criterion}

Let $B$ have columns $(1,b_i)$ with $b_i\in\mathbb R^k$, $1\le i\le n$. Fix $m\in\mathbb R^k$ such that
\[
\mathcal F=\{q\in\mathbb R^n:q>0,\ Bq=(1,m)\}\ne\varnothing,
\]
where positivity is componentwise. For $\theta\in\mathbb R^k$ put
\[
Z_q(\theta)=\sum_{j=1}^n q_j e^{\theta\cdot b_j},\qquad
(T_\theta q)_i=\frac{q_i e^{\theta\cdot b_i}}{Z_q(\theta)}.
\]
For positive distributions $w,p$ define
\[
D_f(w\Vert p)=\sum_{i=1}^n p_i f(w_i/p_i),\qquad
D_{\mathrm{KL}}(w\Vert p)=\sum_{i=1}^n w_i\log(w_i/p_i).
\]
Here $f$ is finite and convex on $(0,\infty)$ with $f(1)=0$, and KL denotes Kullback–Leibler divergence (relative entropy). We call such an $f$ a generator and the distinct $b_i$ the sites. The test is anchored at $q$ because the same feasible distribution supplies the starting point for the tilt and the proposed minimizer. We require
\begin{equation}\label{eq:anchor}
D_f(q\Vert T_\theta q)\le D_f(w\Vert T_\theta q)
\qquad(q,w\in\mathcal F)
\end{equation}
for $\theta$ in a dense subset of $\mathbb R^k$. For fixed $q,w$ both sides are continuous in $\theta$ by continuity of finite convex functions on open intervals. Thus~\eqref{eq:anchor} holds for all $\theta$.

Retain each distinct column of $B$ once to obtain $\bar B$ with $N$ columns.

\begin{theorem}\label{res:criterion}
Every generator satisfying~\eqref{eq:anchor} has the form
\begin{equation}\label{eq:generator}
f(u)=cu\log u+A(u-1),\qquad c\ge0,\quad A\in\mathbb R,
\end{equation}
if and only if ${\operatorname{rank}\bar B<N}$.
\end{theorem}

Every generator of the form~\eqref{eq:generator} gives $D_f=cD_{\mathrm{KL}}$ on probability distributions because the affine term sums to zero. The rank condition says exactly that the distinct $b_i$ are affinely dependent. The criterion is independent of $m$ whenever $\mathcal F$ is nonempty. For example, fixing both coordinate means on the four vertices of a square gives rank three, although no three vertices are collinear.

\subsection*{Relation to earlier work}

Section~6 of \cite{J1} asks for a necessary and sufficient condition for identification with several statistics. Its equation (12) is~\eqref{eq:anchor}, since a tilt along the normalization row cancels. Theorem~\ref{res:criterion} answers that question. The isolated triple of \cite[Theorem~5]{J1} has three distinct columns of rank two. The same holds in \cite[Proposition~6]{J1}, since a repeated pair would give a kernel vector vanishing at the third site, contrary to the full-support hypothesis on the one-dimensional kernel. Both results therefore follow from Theorem~\ref{res:criterion}. For affine dimension one, \cite[Corollary~7]{J1} and the subsequent two-level argument already give the classification. We include a proof for completeness. The new case is affine dimension at least two.

The KL identity used below belongs to the classical geometry of information projections \cite{C75}. Shore and Johnson \cite{SJ} and Csiszár \cite{C91} give axiomatic treatments of inference across constraints. For the discrete case, Johnson and Shore \cite{JS} supplement the original axioms of \cite{SJ} with the requirement that a vacuous constraint leave the prior unchanged.

Bec, Le Corre and Garivier \cite[Definitions~5 and~8, Theorem~10]{BLG} consider a fixed linearly independent family of generalized moments including the constant function and at least one nonconstant statistic. Their moment-matching property, also presented in \cite[slide~50]{G}, is required on every finite subset of $\mathbb R$ and for every full-support reference probability. For each input distribution, projection in the second argument onto the associated $f$-dependent family must select the member with the same moments whenever that member exists. This characterizes KL up to equivalence among strictly convex $C^2$ generators.

Vecer \cite[Theorem~6]{V} characterizes the logarithmic generator through invariance across likelihood-ratio families under changes of numeraire, with the variable distribution in the second KL argument. Here we minimize over the first argument on one fixed alphabet with one fixed feasible set. The reference distributions come from ordinary exponential tilts independent of $f$, and we assume no smoothness of $f$.

\section{Reduction and a removable vertex}\label{sec:reduction}

Partition the indices into groups $G$ of equal columns. Write $W_G,Q_G,P_G$ for the group masses of $w,q,p=T_\theta q$. The tilt preserves the conditional distribution of $q$ in each group. Any two positive feasible grouped distributions can be lifted using the same positive within-group conditionals for both. Then $w_i/p_i=W_G/P_G$ on $G$, and both divergences in~\eqref{eq:anchor} equal the corresponding grouped divergences. Thus~\eqref{eq:anchor} implies all grouped tests.

If $\bar B$ has independent columns, the constraints fix all group masses, so $W_G=Q_G$. Jensen’s inequality gives
\[
\sum_{i\in G}p_i f(w_i/p_i)\ge P_G f(W_G/P_G)
=P_G f(Q_G/P_G)=\sum_{i\in G}p_i f(q_i/p_i).
\]
Every generator passes, including $(u-1)^2$, whose second derivative cannot equal $c/u$ on $(0,\infty)$. This proves necessity of the rank condition. Henceforth we work with the $N$ distinct columns, relabel the grouped matrix and feasible set as $B,\mathcal F$, and assume $\operatorname{rank}B<N$. All sums over sites now run from $1$ to $N$ unless otherwise indicated.

\begin{lemma}\label{res:vertex}
Under this dependence assumption, some vertex $b_i$ of the convex hull admits a nonnegative distribution $r$ with $Br=(1,m)$ and $r_i=0$. There is a minimally dependent set of columns (a circuit) indexed by a set $I$ containing $i$.
\end{lemma}

\begin{proof}
Start with $\bar q\in\mathcal F$. Replace the mass of each nonvertex by its distribution over vertices in a convex representation. Every vertex retains positive mass. If the augmented vertex columns are dependent, move the vertex weights along a nonzero dependence. Its coefficients sum to zero and hence have both signs. Stop when the first weight vanishes. If the vertex columns are independent, there must be a nonvertex. Increase its weight from zero while subtracting the same amount distributed according to its convex representation until a vertex weight vanishes.

In either case denote the resulting distribution by $r$ and a vanishing vertex index by $i$. Since $B(\bar q-r)=0$ and $\bar q_i-r_i>0$, column $i$ lies in the span of the others. An inclusion-minimal subset spanning it is independent. Adjoining $i$ gives the desired circuit.
\end{proof}

Let $z$ span the kernel on $I$, extended by zeros. Minimality gives nullity one and $z_j\ne0$ for every $j\in I$. We have $\sum_j z_j=0$ and $\sum_j z_j b_j=0$. A circuit with two columns would force them to coincide by normalization, so $|I|\ge3$.

\section{A local equation}

Put
\[
h(x)=f'_+(e^x),\qquad X_j(q,\theta)=\log Z_q(\theta)-\theta\cdot b_j.
\]
The function $h$ is nondecreasing and locally bounded. The set $E$ of $x$ where $f$ is nondifferentiable at $e^x$ is countable by convexity. If $x_j=X_j(q,\theta)\notin E$ for all $j\in I$, apply~\eqref{eq:anchor} to $w=q+\tau z$ for small $\tau$ of either sign, holding the reference fixed. Differentiation at zero gives the circuit equation
\begin{equation}\label{eq:circuit}
\sum_{j\in I} z_j h(x_j)=0.
\end{equation}
Only coordinates in $I$ vary. Also $\sum_{j\in I}z_j x_j=0$ for every $q,\theta$.

\begin{lemma}\label{res:local}
If $q\in\mathcal F$ and
\[
\Lambda(\theta)=\sum_{j\in I}z_j e^{\theta\cdot b_j}\ne0,
\]
then $h$ is affine in a neighborhood of each $X_j(q,\theta)$ for $j\in I$.
\end{lemma}

\begin{proof}
Now vary the anchor itself. For $(s,\eta)$ near $(\log Z_q(\theta),\theta)$ set
\[
\epsilon=\frac{e^s-Z_q(\eta)}{\Lambda(\eta)}.
\]
Then $q+\epsilon z$ remains positive and feasible, and its log-normalizer at $\eta$ equals $s$. The linear map $(s,\eta)\mapsto(s-\eta\cdot b_j)_{j\in I}$ has image $z^\perp$ in $\mathbb R^I$ by the circuit rank. It is open onto that image. Hence the attainable arguments contain a relatively open neighborhood in $z^\perp$. Each coordinate is nonconstant there, so the tuples with any coordinate in $E$ form a null set for relative Lebesgue measure. Thus~\eqref{eq:circuit} holds almost everywhere on this neighborhood.

This is a local Pexider equation (compare \cite{RB}). We give the argument for almost-everywhere equality. Fix $j\in I$, let $J=I\setminus\{j\}$ and eliminate $x_j$ by writing
\[
y=x_j=\sum_{\ell\in J}a_\ell x_\ell,\qquad a_\ell=-z_\ell/z_j.
\]
Choose distinct $\alpha,\beta\in J$. Use $y$ and $\xi_\ell=x_\ell$ for $\ell\in J\setminus\{\alpha\}$ as coordinates. In a small product box around the point take a smooth compactly supported test function
\[
\Phi=\rho(y)\prod_{\ell\in J\setminus\{\alpha\}}\psi_\ell(\xi_\ell),
\qquad \int\psi_\ell=1,
\]
with $\rho$ arbitrary in the first interval. Integrate~\eqref{eq:circuit} against $\partial_{x_\alpha}\partial_{x_\beta}\Phi$ in the original free coordinates. Each term $h(x_\ell)$ for $\ell\in J$ is independent of at least one of $x_\alpha,x_\beta$, so its integral vanishes. For the remaining term use
\[
\partial_{x_\alpha}\partial_{x_\beta}\Phi
=a_\alpha(\partial_y\partial_{\xi_\beta}+a_\beta\partial_y^2)\Phi.
\]
The first term integrates to zero in $\xi_\beta$. The constant Jacobian yields
\[
0=\frac{z_j a_\alpha a_\beta}{|a_\alpha|}\int h(y)\rho''(y)\,dy.
\]
The coefficient is nonzero. Thus $h''=0$ in distributions on the first interval, so $h$ agrees almost everywhere there with an affine function. Monotonicity gives equality at every interior point by approaching from both sides through the set of agreement.
\end{proof}

\section{Covering the line and removing exceptional arguments}\label{sec:cover}

Work in the affine span of the sites, translated and identified with $\mathbb R^d$. Translation adds a common constant to the exponents and projection of the parameter onto the span of site differences preserves their differences. Thus the family of tilts and all arguments $X_j$ are unchanged. The dependence of distinct columns implies $d\ge1$.

Choose $v$ strictly exposing $b_i$ with all projections $v\cdot b_j$ distinct. Strict separation from the convex hull of the other points gives an open set of exposing vectors, from which we remove finitely many hyperplanes. Put $\delta_j=v\cdot(b_i-b_j)$, so $\delta_i=0$ and $\delta_j>0$ for $j\ne i$. Then
\begin{equation}\label{eq:line}
X_i(q,tv)=\log\sum_j q_j e^{-t\delta_j}
\end{equation}
decreases strictly from $+\infty$ to $\log q_i$ as $t$ runs over $\mathbb R$. The analytic function $\Lambda(tv)$ has isolated zeros since $e^{-tv\cdot b_i}\Lambda(tv)\to z_i\ne0$ as $t\to+\infty$.

\begin{lemma}\label{res:countable}
The set $S$ of points where $h$ is not locally affine is closed and countable.
\end{lemma}

\begin{proof}
Its complement is open by definition. With $r,\bar q$ from Lemma~\ref{res:vertex}, take
\[
q^{(\nu)}=(1-1/\nu)r+\bar q/\nu,\qquad \nu\ge1.
\]
These positive feasible distributions satisfy $q_i^{(\nu)}\to0$. For each one,~\eqref{eq:line} and Lemma~\ref{res:local} cover $(\log q_i^{(\nu)},\infty)$ except possibly for the images of the isolated zeros of $\Lambda(tv)$. The intervals cover $\mathbb R$, so $S$ is contained in a countable union of countable sets.
\end{proof}

\subsection*{Case $d\ge2$}

Fix any $x\in\mathbb R$. Choose $q$ with $\log q_i<x$ as in Lemma~\ref{res:countable} and abbreviate $X_j(q,\theta)$ to $X_j(\theta)$. The level $M=\{\theta:X_i(\theta)=x\}$ is nonempty by~\eqref{eq:line}. Writing $p=T_\theta q$ and $\mu=\sum_j p_j b_j$, we have
\[
\nabla X_i=\mu-b_i,\qquad
\nabla^2 X_i=\sum_j p_j(b_j-\mu)(b_j-\mu)^\top.
\]
The gradient never vanishes because $b_i$ is a vertex and all weights are positive. The Hessian is positive definite because the sites affinely span $\mathbb R^d$. Thus $M$ is a smooth hypersurface. No nonempty relatively open subset of $M$ lies in an affine hyperplane. Indeed, such a subset would be locally open in that hyperplane by the inverse function theorem in equal dimensions. It would contain a nontrivial segment since $d-1\ge1$, contradicting strict convexity of $X_i$.

On $M$ we have $X_j=x+\theta\cdot(b_i-b_j)$. For $j\in I\setminus\{i\}$ and $s\in S$, the condition $X_j=s$ therefore cuts out a relatively closed set with empty interior in $M$, since $b_i\ne b_j$. The closed subset $M$ of Euclidean space is complete. By the Baire category theorem there exists $\theta_0\in M$ avoiding all these countably many sets. For each such $j$ there is an affine function $L_j$ with $h(X_j(\theta))=L_j(X_j(\theta))$ near $\theta_0$. Continuity of $h$ at those arguments implies differentiability of $f$ at the corresponding ratios, since the left limit of the right derivative of a convex function is its left derivative.

Choose a line through $\theta_0$ transverse to $M$. Inverting $X_i$ on it gives a smooth parametrization $\theta(y)$ with $X_i(\theta(y))=y$ near $x$. For $y\notin E$,~\eqref{eq:circuit} gives
\[
h(y)=-\frac1{z_i}\sum_{j\in I\setminus\{i\}}z_j L_j(X_j(\theta(y))).
\]
This step uses~\eqref{eq:anchor} at a fixed anchor and requires no condition on $\Lambda$. The right side is smooth, and monotonicity extends equality to the whole interval. Hence $h$ is smooth near every $x$. By Lemma~\ref{res:countable} its continuous second derivative vanishes on the dense complement of $S$, hence everywhere.

\subsection*{Case $d=1$}

The circuit consists of three distinct points. The middle site is a strict convex combination of the endpoints. Strict convexity of the exponential in the site coordinate for $t\ne0$ gives $\Lambda(tv)\ne0$ for every such $t$. Since $X_i(q,0)=0$, the covering argument of Lemma~\ref{res:countable} gives $S\subseteq\{0\}$. Local affine expressions agree on overlapping intervals, so $h$ has a single affine expression $L_-$ on the negative half-line and $L_+$ on the positive half-line.

Fix $q$. For all sufficiently large positive $t$, $X_i(q,tv)<0$ and every other argument $X_j(q,tv)=X_i(q,tv)+t\delta_j$ is positive. At each of these arguments $h$ is continuous, so $f$ is differentiable at the corresponding ratio and~\eqref{eq:circuit} applies. Subtracting $\sum_{j\in I}z_j L_+(X_j)=0$ gives
\[
z_i\bigl(L_-(X_i)-L_+(X_i)\bigr)=0.
\]
These $X_i$ range over an interval by~\eqref{eq:line}, so the two affine functions coincide. Monotonicity fixes the value at zero.

\begin{proof}[Completion of the proof of Theorem~\ref{res:criterion}]

In both cases $h(x)=cx+C$ with $c\ge0$. Integrating $f'_+(u)=c\log u+C$ from $1$ to $u$ gives~\eqref{eq:generator} with $A=C-c$. This proves sufficiency of the rank condition. Section~\ref{sec:reduction} proved necessity.
\end{proof}

\begin{remark}[KL and ties] For every rank, the affine term in~\eqref{eq:generator} contributes $A\sum_i(w_i-p_i)=0$. On $\mathcal F$,
\[
D_{\mathrm{KL}}(w\Vert T_\theta q)
=D_{\mathrm{KL}}(w\Vert q)+\log Z_q(\theta)-\theta\cdot m.
\]
Thus the gap in~\eqref{eq:anchor} is $cD_{\mathrm{KL}}(w\Vert q)\ge0$ for every generator~\eqref{eq:generator}. If $c=0$ the divergence vanishes identically. Under the rank condition the circuit perturbation, lifted as in Section~\ref{sec:reduction} if necessary, provides distinct feasible distributions. Uniqueness in even one test then forces $c>0$, which in turn gives uniqueness in every test.

\end{remark}

\section{Restricting the tilt parameters}\label{sec:restricted}

Return to the original $B$ with $n$ columns, allowing repetitions. Keep the full constraints on $q,w$ but test~\eqref{eq:anchor} only for $\theta$ in a linear subspace $V\subseteq\mathbb R^k$. Let $\pi$ be orthogonal projection onto $V$, put $\sigma_j=\pi(b_j)$, and write $R=\operatorname{row}(B)$. A function $g$ on the projected sites gives the vector $(g(\sigma_j))_{j=1}^n$.

\begin{proposition}\label{res:restricted}
(a) The following three statements are equivalent.

(i) Every generator passes the restricted tests.

(ii) The generator $f(u)=(u-1)^2$ passes the restricted tests.

(iii) Every function on the projected sites gives a vector in $R$.

(b) If every polynomial on $V$ of total degree at most three gives a vector in $R$, then the strictly convex generator
\[
f_3(u)=\int_1^u(\log \omega)^3\,d\omega
\]
passes the restricted tests with a unique minimizer at each anchor. It is not of the form~\eqref{eq:generator}.
\end{proposition}

\begin{proof}
Write $p=T_\theta q$ and $x_j=\log Z_q(\theta)-\theta\cdot \sigma_j$ for $\theta\in V$. Since $f'_+(q_j/p_j)=h(x_j)$ is a subgradient of $f$ at $q_j/p_j$, we have
\begin{equation}\label{eq:support}
D_f(w\Vert p)-D_f(q\Vert p)
\ge \sum_{j=1}^n(w_j-q_j)h(x_j).
\end{equation}
The right side vanishes whenever $(h(x_j))_j\in R$, since $w-q\in\ker B$. This proves $\mathrm{(iii)}\Rightarrow\mathrm{(i)}$ in (a), and $\mathrm{(i)}\Rightarrow\mathrm{(ii)}$ is immediate.

For $\mathrm{(ii)}\Rightarrow\mathrm{(iii)}$, fix a single $q\in\mathcal F$. At each $\theta\in V$, differentiate in the first argument at $q$ along every vector in $\ker B$. Both signs are feasible locally, so the gradient $2(q_j/p_j-1)_j$ belongs to $R$. The normalization row belongs to $R$ and $Z_q(\theta)>0$, hence
\[
(e^{-\theta\cdot \sigma_j})_{j=1}^n\in R\qquad(\theta\in V).
\]
Let $N_V$ be the number of distinct projected sites. If $N_V=1$, the normalization row suffices. Otherwise choose $v\in V$ separating the distinct projected sites by avoiding finitely many proper hyperplanes. For $\theta=\ell v$, $\ell=0,\ldots,N_V-1$, the displayed vectors are powers of the $N_V$ distinct values of $e^{-v\cdot \sigma_j}$, repeated on equal projected sites. Vandermonde interpolation gives every function on those sites, proving (iii).

For (b), $f_3'(u)=(\log u)^3$ is strictly increasing and $h(x)=x^3$ is not affine. Each $x_j^3$ is the value at $\sigma_j$ of the same polynomial of degree at most three, so~\eqref{eq:support} proves the claim. Strict convexity makes the inequality strict for $w\ne q$.
\end{proof}

\subsection*{Consequences of Proposition~\ref{res:restricted}}

\begin{corollary}[Finite test at one anchor]\label{res:finite}
Let $N_V$ be the number of distinct projected sites. Fix any $q\in\mathcal F$ and choose $v\in V$ such that $v\cdot\sigma_j$ takes distinct values on distinct projected sites. Put $f_2(u)=(u-1)^2$. Every generator passes all tests restricted to $V$ if and only if
\[
q\in\operatorname*{arg\,min}_{w\in\mathcal F}D_{f_2}(w\Vert T_{\ell v}q)
\qquad(\ell=1,\ldots,N_V-1).
\]
For $N_V=1$ the list of tests is empty.
\end{corollary}

\begin{proof}
Necessity follows by testing $f_2$ at the specified references. Conversely, the gradient argument in Proposition~\ref{res:restricted}(a) puts the vectors $(e^{-\ell v\cdot\sigma_j})_{j=1}^n$ in $R$ for each indicated $\ell$. The vector for $\ell=0$ is the normalization row. These $N_V$ vectors span all functions on the projected sites by Vandermonde interpolation, so Proposition~\ref{res:restricted}(a)(iii) holds. This also covers $N_V=1$, when the normalization row alone suffices.
\end{proof}

\begin{corollary}[Dichotomy for unrestricted tilts]\label{res:dichotomy}
For $V=\mathbb R^k$, every generator passes if ${\operatorname{rank}\bar B=N}$. If ${\operatorname{rank}\bar B<N}$, precisely the generators in~\eqref{eq:generator} pass.
\end{corollary}

\begin{proof}
For full parameters, the vectors of values of functions on the sites form the $N$-dimensional space of vectors constant on each group of repeated columns. This space contains $R$, whose dimension is $\operatorname{rank}\bar B$. Thus Proposition~\ref{res:restricted}(a)(iii) holds exactly in the full column rank case for $\bar B$. In the remaining case Theorem~\ref{res:criterion} forces~\eqref{eq:generator}, and the KL identity in Section~\ref{sec:cover} shows that all generators in~\eqref{eq:generator} pass.
\end{proof}

\subsection*{Three examples of restriction to a line}

The first example shows how a restriction can make every generator pass. The next two exhibit an intermediate case excluded for unrestricted tilts by Corollary~\ref{res:dichotomy}. In particular, failure of the finite test in Corollary~\ref{res:finite} alone does not identify KL.

\par\smallskip\noindent\textbf{A square.} Take $(0,0),(1,0),(0,1),(1,1)$ and $\theta=(t,0)$. Every function of the first coordinate on $\{0,1\}$ is affine there. Thus Proposition~\ref{res:restricted}(a) applies, although the full tests identify KL by Theorem~\ref{res:criterion}.

\par\smallskip\noindent\textbf{Five sites on a cubic curve.} Choose distinct real numbers $a_1,\ldots,a_5$ and put $b_j=(a_j,a_j^2,a_j^3)$. The augmented matrix has rank four by the Vandermonde determinant, so unrestricted tilts identify KL. On the line $\theta=(t,0,0)$, the row space contains the evaluations of all polynomials in $a_j$ of degree at most three. Hence $f_3$ passes by Proposition~\ref{res:restricted}(b). Explicitly, the right side of~\eqref{eq:support} is
\[
\sum_{j=1}^5(w_j-q_j)(\log Z_q(\theta)-ta_j)^3=0
\]
by equality of the moments of degrees zero through three. Yet the five projected sites are distinct, so all functions on them span $\mathbb R^5$. Proposition~\ref{res:restricted}(a) shows that the quadratic generator fails. Thus some generators are excluded even though KL is not identified.

\par\smallskip\noindent\textbf{Five sites with fixed endpoint masses.} The polynomial condition in Proposition~\ref{res:restricted}(b) is not necessary for failure of identification. Index the sites by $j=0,\ldots,4$ and take
\[
b_j=(j,\mathbf 1_{\{j=0\}},\mathbf 1_{\{j=4\}}),\qquad
m=(2,1/5,1/5),\qquad V=\{(t,0,0):t\in\mathbb R\}.
\]
The uniform distribution is feasible. The endpoint constraints fix $q_0=q_4=1/5$, and the remaining mass and first moment give
\[
\ker B=\operatorname{span}\{z\},\qquad z=(0,1,-2,1,0).
\]
Hence $B$ has rank four and the full tests identify KL. Yet $\sum_{j=0}^4 z_j j^2=2$, so even the evaluations of the squared first coordinate lie outside $R$.

For $p=T_{(t,0,0)}q$ and $j=1,2,3$ we have
\[
\frac{q_j}{p_j}=\sum_{\ell=0}^4 q_\ell e^{t(\ell-j)}
\ge \frac15\bigl(e^{-tj}+e^{t(4-j)}\bigr)\ge\frac15.
\]
For $t\ge0$ the second exponential is at least one, and for $t\le0$ the first is. Define
\[
f_*(u)=u\log u+(1/5-u)_+^3,\qquad a_+=\max\{a,0\}.
\]
The added term has continuous second derivative $6(1/5-u)_+$, including at $u=1/5$. Since $(1/5-1)_+=0$, we have $f_*(1)=0$. Moreover, $f_*$ is a strictly convex $C^2$ generator since
\[
f_*''(u)=1/u+6(1/5-u)_+>0.
\]
It agrees with $u\log u$ on $[1/5,\infty)$ but differs below $1/5$, so it cannot have form~\eqref{eq:generator}. In the objective difference between $w$ and $q$, the added term cancels at the endpoints because $w_j=q_j$ there. At the three interior sites it vanishes at the anchor and is nonnegative at $w$. The KL identity in Section~\ref{sec:cover} therefore gives
\[
D_{f_*}(w\Vert p)-D_{f_*}(q\Vert p)
=D_{\mathrm{KL}}(w\Vert q)+\sum_{j=1}^3 p_j(1/5-w_j/p_j)_+^3.
\]
Thus every restricted test has the unique minimizer $q$. The lower bound is needed only for the anchor ratios on coordinates that can vary.

In fact $f_3$ itself fails here. For the given anchor $q$, put $\lambda_t=\log Z_q((t,0,0))$. The directional derivative of $D_{f_3}(\cdot\Vert p)$ at $w=q$ along $z$ is
\[
\sum_{j=1}^3 z_j(\lambda_t-tj)^3=6t^2(\lambda_t-2t)>0\qquad(t\ne0),
\]
by strict Jensen applied to the exponential and $\sum_j j q_j=2$. A small feasible step along $-z$ decreases the objective. Thus the two five-site examples exhibit distinct reasons for failure of identification.

\subsection*{Open problem}

For a given configuration and feasible target, characterize the subspaces $V$ for which the restricted tests force~\eqref{eq:generator}. Proposition~\ref{res:restricted}(a) settles when every generator passes. Outside that case, a classification must account both for relations among functions of the projected sites and for the range of anchor ratios on coordinates that can vary. The proof of Theorem~\ref{res:criterion} uses a positive feasible distribution and gives no quantitative rate for approximate inequalities.

\phantomsection

\section*{AI assistance}\addcontentsline{toc}{section}{AI assistance}
\small
ChatGPT (GPT-6.3 Astra), including the use of Codex, developed and verified the mathematical arguments, investigated prior work, drafted and revised the manuscript, and prepared and checked the LaTeX source and PDF. ChatGPT derived the converse in Proposition 5(a) by Vandermonde interpolation, removed the redundant zero tilt from the finite test, and checked the fixed-endpoint example algebraically and numerically. Claude Opus 5.6 provided AI review of successive drafts, checked references and formatting, and suggested the test-function argument in Lemma 3, the sufficient conditions in Proposition 5, the finite test and dichotomy in Corollaries 6 and 7, and the three examples in Section 5. For the fixed-endpoint example, ChatGPT introduced a convex correction preserving strict convexity, and Claude Opus 5.6 suggested the cubic correction giving a twice continuously differentiable generator.
\end{document}